\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[One turn and uniqueness]{One turn and uniqueness for maximum hulls\\ of many-sided odd polygon chains}
\begin{abstract}
For $n\ge3$ and odd $k\ge64n^{3/2}$ there is a unique
edge-connected animal of $n$ regular $k$-gons of maximum
convex hull area up to isometry. This removes the arithmetic
restrictions from earlier uniqueness results in this range.
We compare the force vectors of a maximizing list and a
shifted copy. Along the overlap the nonzero offset changes
can switch sign only once. A tie between inequivalent shapes
would now give signed points on an open semicircle with at
most two changes of sign and vanishing first and second
moments. A quadratic separator excludes this pattern.
\end{abstract}
\maketitle

\section{Statement}
Consider congruent regular polygons with disjoint interiors
whose graph of shared whole edges is connected. The objective
is the area of the convex hull of their union \cite[II.9]{K}.
\begin{theorem}\label{main}
Let $n\ge3$ and $k\ge64n^{3/2}$ be integers with $k$ odd.
Among animals of $n$ regular $k$-gons there is precisely one
maximizer up to isometry.
\end{theorem}

The value and a minimum cut algorithm are given in \cite{Many}.
The issue here is whether that optimization can produce two
genuinely different shapes. Paper 036 \cite{Many} proves
uniqueness for odd $n$ and for several common divisor regimes
when $n$ is even. Paper 063 \cite{Round} gives a direct
rounding rule under a discrepancy hypothesis. We do not
require common rounding. We use the list reduction, rigidity,
exceptional pair identity and field estimates of \cite{Many},
but none of its finite enumeration of coefficient patterns.

\section{Relative labels}
Assume $n$ even and put $g=\gcd(n,k)$, $N=n/g$, $K=k/g$,
$t=\pi/k$. By \cite[Corollary 10]{Many} we may suppose
$2\varphi(g)\le g$, hence $g\ge105$ since $g$ is odd
and has at least three distinct prime divisors.
Then $N$ is even, $K$ odd, and $n\ge210$.
Here are the inputs from \cite{Many} in relative coordinates.

The last label is a half-integral multiple $(J+1/2)t$.
Cycle it to position zero and take offsets relative to it.
Write $x_0=0$ and index physical steps by $1\le i<n$.
The grid and angles are
\[
 x_i\equiv i(1-K/N)-J-1/2\pmod 2,\qquad
 \theta_i=i\pi/n+t x_i .
\]
The score for a fixed parity of $J$, up to an additive
constant, is
\[
 F(x)=\sum_{0\le i<j<n} b_i b_j\sin(\theta_j-\theta_i),
 \qquad b_0=\cos(t/2)/\cos t,\quad b_i=1\ (i>0).
\]
This uses supplementary angles at the cycled label.
To undo the change of variables take step offsets $x_i-x_1$
and last offset $-x_1$, in mesh units relative to the
regular list. Their windows are respectively $6\sqrt n$
and $7\sqrt n$ in absolute value.

All maximizing lists have the same parity of $J$ and form
a chain under coordinatewise comparison, with corresponding
entries differing by zero or two in absolute value.
Reflection $(Rx)_i=-x_{n-i}$ on physical labels reverses
the chain and preserves the shape up to isometry.
For $m(x)$ the mean including zero, the field lemma of
\cite[Section 9]{Many} gives
\begin{equation}\label{field}
 |m(x)|<0.626,\qquad |x_i-m(x)|<1.123\quad(i>0).
\end{equation}
In particular every single change by $\pm2$ of a physical
entry is feasible after restoring the anchor, even for
$i=1$. The resulting offsets have absolute value below six.
The angles of the original list and of these variants are
strictly increasing in $[0,\pi)$ since $6t<\pi/n$.

\section{A shift comparison}
\begin{lemma}\label{turn}
For any maximizing list $x$ and any positive multiple $p$
of $2N$ smaller than $n$, the sequence
\[
                 x_{i+p}-x_i,\qquad 1\le i<n-p,
\]
after zeros are omitted, has at most one sign change.
\end{lemma}
\begin{proof}
Write $e(a)=(\cos a,\sin a)$, $e^\perp(a)=(-\sin a,\cos a)$.
Define a vector just before each physical index by
\[
 B_i=\sum_{j<i} b_j e(\theta_j)-\sum_{j\ge i}b_j e(\theta_j).
\]
Then $B_{i+1}=B_i+2e(\theta_i)$. With the self term
excluded the vector is $A_i=B_i+e(\theta_i)$. For a
candidate angle $\theta$ at $i$ the varying part of $F$
is $\det(A_i,e(\theta))$. Its value at $\mu+t$ minus
that at $\mu-t$ is $2\sin t\, A_i\cdot e(\mu)$.

Let $Q$ rotate through $-p\pi/n$ and put
$D_i=QB_{i+p}-B_i$. The aligned angles are
$\theta'_i=i\pi/n+t x_{i+p}$ and $\theta_i$.
Their difference is zero or $\pm2t$ by the grid and
\eqref{field}. At a mismatch put
$\epsilon_i=(x_{i+p}-x_i)/2$ and
$\mu_i=(\theta'_i+\theta_i)/2$.
The two single-coordinate comparisons at $i+p$ and $i$
give
\[
 \epsilon_i(QA_{i+p}-A_i)\cdot e(\mu_i)\ge0.
\]
The removed self terms have equal projections. Thus
\begin{equation}\label{step}
 \epsilon_i D_i\cdot e(\mu_i)\ge0,\qquad
 D_{i+1}=D_i+4\epsilon_i\sin t\,e^\perp(\mu_i).
\end{equation}
At a match the vector stays fixed. No periodicity of the
special label or of the vector at the ends is assumed.

Suppose there are consecutive runs of signs $+,-,+$.
Let $a$ be the last midpoint angle in the first run,
$b$ the first in the second, $c$ the first in the third.
They satisfy $0<a<b<c<\pi$. Let $D$ be the vector after
the update at $a$ and before the one at $b$. Then
$D\cdot e(a)\ge0$ by perpendicularity and $D\cdot e(b)\le0$.
The identity
\[
 \sin(b-a)e(c)=\sin(b-c)e(a)+\sin(c-a)e(b)
\]
gives $D\cdot e(c)\le0$. Every update in the second run
strictly decreases this projection, since
$e^\perp(\mu)\cdot e(c)=\sin(c-\mu)>0$. This contradicts
\eqref{step} at $c$. Negating the vectors and signs excludes
$-,+,-$ as well.
\end{proof}

\section{Two moments on a semicircle}
\begin{lemma}\label{moments}
Let $0<\lambda_1<\cdots<\lambda_l<\pi$ with $l>0$,
and let $h_i$ be nonzero real numbers. If
\[
 \sum_i h_i e^{\mathrm i\lambda_i}=
 \sum_i h_i e^{2\mathrm i\lambda_i}=0 ,
\]
then the signs change at least three times.
\end{lemma}
\begin{proof}
If there are at most two changes, up to an overall sign
the positive entries form a nonempty consecutive block.
Enclose exactly this block in $(m-s,m+s)\subset(0,\pi)$
with endpoints off the sample and $0<s<\pi/2$. Put
$u=\cos m$, $v=\sin m$ and $d=\cos s$.
For $x=\cos\lambda$, $y=\sin\lambda$ consider
\begin{align*}
 (ux+vy-d)(v+2dy)
 &=vu x+(v^2-2d^2)y\\
 &\quad +du(2xy)-dv(x^2-y^2).
\end{align*}
The second factor is positive and the first is positive
exactly in the selected interval. The weighted sum is
therefore strictly positive, whereas the expansion gives
zero by both moment identities.
\end{proof}

\section{Excluding a third list}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose at least three lists maximize. Take the least $U$
and an interior list $V\le RV$, possible by order reversal.
Write $V-U=2\mathrm{1}_P$ on physical positions, $P\ne\varnothing$,
and $P^*=\{n-i:i\in P\}$. Since
$U_i+U_{n-i}\ge-2$ and $V_i+V_{n-i}\le0$, the sets
$P,P^*$ are disjoint and the first inequality is an
equality on their union. Write $z_i=U_i+1$ there.
Then $z_{n-i}=-z_i$ and, on $P$,
\[
          -0.749<z_i=V_i-1<0.123
\]
by \eqref{field} and $m(V)\le0$.

Fix $0\le a<N$ and write $i=a+jN$, $0\le j<g$,
omitting $i=0$. The exceptional identity of
\cite[proof of Corollary 10]{Many} reads, for
$\rho=\exp(\mathrm i\pi/g)$,
\[
 \sum_j\rho^j\left(
 e^{\mathrm i\pi V_i/2}-e^{\mathrm i\pi U_i/2}
 +e^{-\mathrm i\pi V_{n-i}/2}-e^{-\mathrm i\pi U_{n-i}/2}
 \right)=0 .
\]
Indeed the variable-mesh identity there separates gaps
modulo $N$ by fractional frequency, divides out $\cos t$
and specializes at $\pi/2$. The remaining pairs are
precisely those at the extra label.

After dividing by $-2$, the bracket contributes
$e^{\mathrm i\pi(z_i-1)/2}$ on $P$ and
$e^{\mathrm i\pi(z_i+1)/2}$ on $P^*$. By the grid, after
removing a common phase these contributions are signed
powers $\mathrm i^{j(N-K)}$.
Even and odd $j$ separate because $\mathrm i\notin\mathbb Q(\rho)$,
as adjoining it doubles the cyclotomic degree for odd $g$.
Within each parity all occupied $z_i$ coincide, since they
are congruent modulo two and lie in $(-0.749,0.749)$.
Thus in each residue modulo $2N$, with
$h_i=\mathrm{1}_P(i)-\mathrm{1}_{P^*}(i)$, we have
\[
                   \sum_i h_i e^{\mathrm i\pi i/n}=0 .
\]
Here multiplication by a common phase accounts for $a$.
Writing $i=i_0+2Nq$ and removing the phase of $i_0$ gives
an integer polynomial vanishing at a primitive $g$-th
root. The square of that root is also a primitive root since $g$ is odd,
so restoring the squared phase gives
$\sum_i h_i e^{2\mathrm i\pi i/n}=0$.

Take a residue meeting $P$. On the nonzero positions of
$h$ the entries of $V$ equal $z+1$ on $P$ and $z-1$ on
$P^*$ with the same $z$. By Lemma~\ref{turn} with $p=2N$
the list of $V$ in this residue is first nondecreasing
then nonincreasing, or the reverse, allowing empty parts.
Every subsequence has that property. Hence $h$ has at
most two changes of sign after zeros are removed.
Lemma~\ref{moments} with $\lambda_i=\pi i/n$ contradicts
the two identities. Thus there are at most two lists.
If distinct they are exchanged by reflection, as required.
\end{proof}

The Lean file \texttt{Item21OneTurn.lean} checks the
projection update, propagation along a run, the separator
identity and cancellation of the four real moments.
The reduction to these lemmas, including the earlier
geometric and cyclotomic inputs, remains a written proof.

\end{document}